\documentclass[12pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{txfonts}
\usepackage[left=22.5mm,right=22.5mm,top=30mm,bottom=30mm]{geometry}
\usepackage{microtype}
\usepackage{booktabs,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\makeatletter
\@addtoreset{claim}{theorem}
\makeatother
{\begin{proof}[#1]}%
{\end{proof}}
\hypersetup{
pdftitle={Cubic planar graphs with exactly three Hamiltonian cycles},
pdfauthor={Zhen Liu, Chuanshu Wu, Caihong Yang},
pdfsubject={Cantoni's conjecture on cubic planar graphs with exactly three Hamiltonian cycles},
pdfkeywords={Hamiltonian cycle, cubic planar graph, Cantoni's conjecture, perfect 1-factorization, edge colouring}
}
\title{Cubic planar graphs with\\ exactly three Hamiltonian cycles}
\author{
Zhen Liu\thanks{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350003, China. Email: 1552580575@qq.com}
~~~
Chuanshu Wu\thanks{Center for Discrete Mathematics, Fuzhou University, Fuzhou, Fujian 350003, China. Email: cswu97@126.com}
~~~
Caihong Yang\thanks{School of Mathematics and Physics, China University of Geosciences, Wuhan, China. Research supported by the Scientific Research Funds at China University of Geosciences (Wuhan) (Project No.~2026039). Email: yangch@cug.edu.cn (Corresponding author)}
}
\date{}

\definecolor{accent}{RGB}{17,65,96}
\tikzset{diagram/.style={line width=.58pt,line cap=round,line join=round,
  font=\small,inner sep=2.3pt},heavy/.style={draw=accent,line width=1.65pt},
  vertex/.style={circle,fill=black,inner sep=1.36pt},
  port/.style={font=\small,text=accent,inner sep=2.5pt}}
\newcommand{\av}[1]{\overline{#1}}
\newcommand{\Ftwo}{\mathbb F_2}
\newcommand{\p}{\mathsf p}
\newcommand{\m}{\mathsf m}
\newcommand{\z}{\mathsf z}
\newcommand{\dword}{\partial}
\newcommand{\casehead}[1]{\par\smallskip\noindent\textit{#1.}\enspace}
\newcommand{\walk}{\Rightarrow}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\texttt{doi:#1}}}

\begin{document}
\maketitle
\begin{abstract}
We prove Cantoni's conjecture that every cubic planar graph with exactly
three Hamiltonian cycles contains a triangle. Equivalently, these graphs
are precisely the graphs obtained from \(K_4\) by successively replacing
vertices by triangles. The main step concerns a cubic planar graph
other than \(K_4\) with no nontrivial three-edge cut. Given three
Hamiltonian cycles arising from a perfect \(1\)-factorization, we
find a fourth. We remove the vertices of a face of
length four or five and one further vertex. In the remaining disk we
count spanning path systems, recording which paths meet a specified
boundary path. A parity identity gives an even number of distinct
Hamiltonian completions, exactly one of which is among the three
specified cycles.
\end{abstract}

\medskip
{\small\noindent\textbf{Keywords.} Hamiltonian cycle, cubic planar graph, Cantoni's conjecture,
perfect \(1\)-factorization, edge colouring.

\par}

\section{Introduction}\label{sec:intro}
All graphs are finite, simple and nonempty. We count Hamiltonian cycles
by their edge sets and write \(h(G)\) for their number in \(G\).
By a theorem of Smith, every edge of a cubic graph lies on an even
number of Hamiltonian cycles \cite{Thomason78,Tutte46}. It follows that
a Hamiltonian cubic graph has at least three Hamiltonian cycles.
One cycle alone would violate the parity condition on its edges.
If there were just two, they would have the same edge set.

There is a simple way to preserve equality in this bound. Replace a
vertex of a cubic graph by a triangle, attaching its three incident
edges to distinct vertices of the triangle. We call this operation a
\emph{triangle expansion}. A Hamiltonian cycle uses exactly two of the
three edges leaving the triangle. The two attachments determine a unique
spanning path through the triangle, so the operation preserves \(h\).
In particular, expanding vertices of \(K_4\) gives planar graphs
with exactly three Hamiltonian cycles.

Cantoni conjectured that every cubic planar graph with exactly three
Hamiltonian cycles contains a triangle
\cite{Thomason78,Tutte76}. The equivalent description by triangle
expansions appears, for instance, in Thomassen and
Zamfirescu~\cite[p.~335]{TZ}. We prove the following result.
We say that a graph has a unique proper three-edge colouring if it
has such a colouring and any two such colourings differ only by a
permutation of the colours.

\begin{theorem}\label{thm:main}
For a cubic planar graph \(G\), the following are equivalent.
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item \(h(G)=3\).
\item \(G\) can be obtained from \(K_4\) by a sequence of triangle
expansions, possibly empty.
\item \(G\) has a unique proper three-edge colouring.
\end{enumerate}
In particular, every graph satisfying \textup{(i)} contains a triangle.
\end{theorem}

\subsection*{Colourings and perfect factorizations}

In a proper three-edge colouring of a cubic graph, each colour class
is a perfect matching. The three matchings form a \emph{perfect
\(1\)-factorization} if the union of any two is a Hamiltonian cycle.
In that case we call the three resulting cycles the \emph{specified
cycles} and write \(C_c\) for the one avoiding colour \(c\).
For arbitrary cubic graphs we have the implications
\[
\begin{gathered}
  \text{unique proper three-edge colouring}\\[-2pt]
  \Downarrow\\[-2pt]
  h(G)=3\\[-2pt]
  \Downarrow\\[-2pt]
  \text{existence of a perfect \(1\)-factorization}.
\end{gathered}
\]
Greenwell and Kronk~\cite[Theorems~4 and~5]{GK} proved the first
implication and showed that triangle expansion preserves uniqueness.
The second implication follows from Smith's theorem, as we recall
in Lemma~\ref{lem:smith}. The last condition alone allows many more
cycles. For instance, the dodecahedral graph has ten distinct
\(1\)-factorizations, all of them perfect
\cite[Proposition~3]{VCZ}. Each Hamiltonian cycle determines its
factorization by alternating two colours around the cycle, so the
dodecahedral graph has \(30\) Hamiltonian cycles.

Greenwell and Kronk~\cite[Conjecture~2]{GK} asked whether uniqueness
follows from having exactly three Hamiltonian cycles. Thomason~\cite{Thomason82} disproved
this for general cubic graphs. The generalized Petersen graphs
\(P(9,2)\) and \(P(15,2)\) illustrate the distinction particularly
well. Recall that \(P(n,2)\) has vertices \(u_i,v_i\) and edges
\(u_iu_{i+1},u_iv_i,v_iv_{i+2}\) for \(i\) modulo \(n\).
Both graphs have girth five and exactly three Hamiltonian cycles,
but only \(P(9,2)\) has a unique proper three-edge colouring
\cite{Schwenk,Thomason82}. Goedgebeur and
\"Osterg{\aa}rd~\cite[Observation~1]{GO} found that, through order
\(32\), the only counterexamples are \(P(15,2)\) and its two
nonisomorphic triangle expansions. In another direction,
Zhang~\cite[Theorem~2.2]{Zhang} proved the converse for cubic graphs
admitting a Hamiltonian weight. Such a weight assigns \(1\) or \(2\)
to each edge, gives every cut even total weight, and requires every
cover by cycles with the prescribed edge multiplicities to consist
of two Hamiltonian cycles.

Fiorini~\cite{Fiorini} posed a related question, also discussed by
Fiorini and Wilson~\cite{FW}. In the cubic case it asks whether every
uniquely three-edge-colourable planar graph contains a triangle. Goldwasser and Zhang first showed that
a smallest counterexample would be cyclically \(5\)-edge-connected
\cite[Theorem~1.4]{GZ96} and later obtained the same conclusion
for every counterexample~\cite[Corollary~1.5]{GZ00}. The hypothesis
in these results is uniqueness of the colouring. To apply them to
a graph with \(h(G)=3\) one would first need to establish uniqueness for that graph.

The dual formulation makes the role of a triangle transparent.
Tait's correspondence~\cite{Tait} relates proper three-edge colourings
of a connected bridgeless cubic plane graph to proper four-colourings
of its faces. Label the four colours by the elements of
\(\mathbb F_2^2\). Across each edge take the sum of the two face
colours. The three sums at a vertex are distinct and nonzero.
Conversely, the three nonzero elements sum to zero at every vertex,
so the edge labels sum to zero around every face of the dual and
hence around every dual cycle. Starting at one face we can therefore
recover all face colours by addition along dual paths, uniquely up
to a common translation. The six invertible linear maps permute the
three nonzero labels in all possible ways. Composing them with the
four translations gives all \(24\) permutations of the face colours,
so the correspondence preserves uniqueness up to permutations.

In the dual, expanding
a vertex to a triangle inserts a new vertex in a triangular face
and joins it to the three corners. The resulting description by
successive insertions is the subject of the corresponding uniqueness
question for plane triangulations, discussed by Fowler~\cite{Fowler}
and Xu, Li and Zhu~\cite{XLZ}. Fowler~\cite[Theorem~2.8.5]{Fowler}
explained how repeated contraction connects Cantoni's conjecture to
the planar converse. Our proof derives all three assertions of
Theorem~\ref{thm:main} without assuming a characterization of
uniquely colourable graphs.

\subsection*{Cycle counts, girth and connectivity}

The restriction to planar graphs is essential even if uniqueness
of the colouring is imposed. Starting with copies of \(P(9,2)\),
one can delete a vertex in each of two copies and join the exposed
neighbours in pairs. Iterating this operation gives infinitely many
triangle-free uniquely three-edge-colourable cubic graphs
\cite{BH,CO}. The operation is the \emph{marriage} of two cubic
graphs in the terminology of Kotzig and Labelle~\cite{KL}.
In Section~\ref{sec:cuts} we use its inverse and keep track of the
number of cycles for each of the three possible pairs of joining
edges.

Goedgebeur, Meersman and Zamfirescu~\cite[Section~3.2]{GMZ}
constructed cubic graphs of girth five with exactly three Hamiltonian
cycles at every even order at least \(34\). Their searches used
\texttt{snarkhunter}~\cite{BGM} for general cubic graphs and
\texttt{plantri}~\cite{BM} for the planar case. They verified
Cantoni's conjecture through order \(48\) and excluded
\(3\)-connected planar examples of girth five through order \(68\).
The reduction to \(3\)-connected graphs is also a consequence of a
parity theorem of Thomason~\cite[Corollary~1.5]{Thomason78}.
For every vertex \(v\) of a cubic graph,
\[
                      h(G-v)\equiv h(G)\pmod 2 .
\]
Thus if \(h(G)=3\), deleting any vertex leaves a Hamiltonian graph,
and deleting any two vertices leaves a connected graph.

The possible values of \(h(G)\) also depend on the cyclic edge
connectivity. A graph is \emph{cyclically \(k\)-edge-connected} if
no cut of size less than \(k\) has a cycle on each shore.
Chia and Yu~\cite{CY} realized every integer at least three in
the class of cyclically \(3\)-edge-connected cubic planar graphs. Chia and
Thomassen~\cite{CT} asked whether every cyclically
\(4\)-edge-connected cubic planar graph of order \(n\) has at least
\(n/2\) longest cycles. For a Hamiltonian graph these are precisely
the cycles counted by \(h(G)\). Pivotto and Royle~\cite{PR} and,
independently, Goedgebeur, Meersman and Zamfirescu~\cite{GMZ}
constructed arbitrarily large graphs in this class with just four
Hamiltonian cycles. The latter authors determined the possible
orders for the value four to be \(38,42\) and every even order at
least \(46\). Corollary~\ref{cor:spectrum} explains why the value
three cannot occur in this class beyond \(K_4\).

Graphs with three Hamiltonian cycles also enter a construction of
Jooken and Zamfirescu~\cite{JZ} for cubic graphs of girth five with
a unique longest cycle. If \(h(G)=3\) and \(v\) has neighbours
\(a,b,c\), then \(G-v\) has exactly one spanning path between each
pair of \(a,b,c\). Indeed, adding \(v\) gives a bijection with the
cycles using the corresponding two edges at \(v\), and each pair
occurs once by Lemma~\ref{lem:smith}. This allows a vertex on a
longest cycle to be replaced by \(G-v\) with a unique traversal
between the prescribed ends. The proof in Section~\ref{sec:cuts}
shows that if \(G\) is planar, every such \(G-v\) still contains a
triangle. Thus a planar choice of \(G\) cannot give a triangle-free
graph by this substitution.

\subsection*{Why a fourth cycle is needed}

Thomason~\cite{Thomason78} extended Smith's theorem to graphs
in which all degrees are odd. His argument gives a procedure for
finding a second Hamiltonian cycle through a prescribed edge of
the first. The search can take exponentially many
steps~\cite{Krawczyk}, even on \(3\)-connected cubic planar
graphs~\cite{BS}. For bipartite Pfaffian graphs of minimum degree
at least three, Bj\"orklund, Kaski and Nederlof~\cite{BKN} gave a
linear-time algorithm to find a second Hamiltonian cycle given one.

The difficulty in our problem is already visible at a single edge.
In a perfect \(1\)-factorization exactly two specified cycles use that edge.
Thus finding another cycle through it may simply recover the other
specified cycle.

We instead count a family of Hamiltonian cycles containing exactly
one specified cycle. A three-edge cut is \emph{nontrivial} if both
shores have at least two vertices. The main step is the following
assertion.

\begin{proposition}\label{prop:fourth}
Let \(G\ne K_4\) be a cubic planar graph with no nontrivial three-edge
cut. Given a perfect \(1\)-factorization of \(G\), there is a Hamiltonian
cycle of \(G\) distinct from all three specified cycles.
\end{proposition}

\subsection*{Outline of the proof}
Section~\ref{sec:cuts} reduces the theorem to
Proposition~\ref{prop:fourth}. The graphs in the proposition are
triangle-free, so a plane embedding has a face \(Y\) of length four or
five. We use one specified cycle to choose a vertex \(A\) on a face
adjacent to \(Y\). We do not need a bound on the distance
from \(A\) to \(Y\) along that face. We retain the intervening vertices and remove
only \(A\) and the vertices of \(Y\). This leaves at most eight places
where a path in the remaining graph can enter or leave the deleted
part.

The disk lemma in Section~\ref{sec:disk} counts systems of disjoint
paths joining these places. Pairing the ends of the paths suffices
to test whether a proposed completion gives a single cycle. This is
the principle behind the matching connectivity matrix of Cygan,
Kratsch and Nederlof~\cite{CKN}. To control parity we need one more
piece of information. We record which paths meet a designated
boundary path \(X\). In Section~\ref{sec:plane} we show that the
systems counted by the lemma complete to distinct Hamiltonian cycles and that exactly one specified
cycle is obtained. The lemma says that the number of systems is even.

Sections~\ref{sec:cutpath}--\ref{sec:tables} prove the disk lemma.
Cutting off \(X\) creates an arbitrary number of new boundary vertices.
A local identity for words in three symbols lets us sum over all of
them at once. Section~\ref{sec:conseq} gives two consequences for the
number of Hamiltonian cycles.
\section{Reduction along three-edge cuts}\label{sec:cuts}

We give a short proof of Smith's parity theorem for cubic graphs
and use it to recover a perfect \(1\)-factorization from the three
cycles. At this point we do not assume uniqueness of the colouring.

\begin{lemma}\label{lem:smith}
Every edge of a cubic graph \(G\) belongs to an even number of
Hamiltonian cycles. If \(h(G)=3\), the complements of the three
Hamiltonian cycles form a perfect \(1\)-factorization.
\end{lemma}

\begin{proof}
Fix an edge \(e\). Count proper three-edge colourings up to permutation
of colours, grouping them by the matching \(M\) containing \(e\).
For each perfect matching \(M\) containing \(e\), an odd cycle of
\(G-M\) precludes such a colouring. If \(G-M\) consists of \(k\)
even cycles, there are \(2^{k-1}\) colourings in this group. We may
alternate the two remaining colours independently on each cycle and
then identify colourings related by swapping these colours everywhere.

Thus the parity of the number of colourings equals the parity of
the number of Hamiltonian cycles avoiding \(e\). The latter parity
is independent of \(e\). At any vertex, the three avoidance counts
sum to \(h(G)\), since each Hamiltonian cycle omits exactly one
incident edge. Consequently each avoidance count has the parity of
\(h(G)\), proving the first assertion.

If \(h(G)=3\), the three avoidance counts at a vertex are positive
odd numbers summing to three. Each is one. Hence every edge belongs
to exactly one of the three complementary matchings. The union of
any two is the cycle complementary to the third.
\end{proof}

\begin{lemma}\label{lem:cut}
A cubic graph with a perfect \(1\)-factorization is \(3\)-edge-connected.
For a nontrivial three-edge cut, let \(G_1,G_2\) be obtained by
contracting one shore and the other, respectively, and deleting the
resulting loops. Both graphs are simple and cubic, inherit the
factorization, and are planar if \(G\) is planar.

Index the three pairs of cut edges in the same order in both graphs.
Let \(a_i\) and \(b_i\) count Hamiltonian cycles using the \(i\)-th pair
in \(G_1\) and \(G_2\), respectively. Then
\begin{equation}\label{eq:glue}
             h(G)=\sum_{i=1}^3 a_i b_i,\qquad a_i,b_i\ge 1 .
\end{equation}
\end{lemma}

\begin{proof}
Each specified cycle uses at least two edges of every cut with
nonempty shores. Each edge can be avoided by one specified cycle,
so every such cut has size at least three.

Both shores of a three-edge cut induce connected subgraphs, since
otherwise a component of a shore would have a smaller edge boundary.
In a nontrivial three-edge cut the three ends on each shore are
distinct. Moving a vertex incident with two or more cut edges to the opposite
shore would leave two nonempty shores and decrease the size of the cut. This proves the assertions about simplicity,
degrees and planarity.

Every Hamiltonian cycle uses a positive even number of cut edges,
hence exactly two. Each cut edge is missed by just one specified
cycle. The cut edges therefore have distinct colours and the three
specified cycles use the three different pairs. Their restrictions
to either shore are spanning paths which become the corresponding
bicoloured Hamiltonian cycles after contraction of the other shore.
In particular \(a_i,b_i\ge 1\).

For any pair of Hamiltonian cycles in \(G_1,G_2\) using the same
two cut edges, delete the contracted vertices and join the two
remaining paths by those edges. This gives a Hamiltonian cycle of
\(G\), and cutting it recovers the original pair. This bijection
proves~\eqref{eq:glue}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Proposition~\ref{prop:fourth}]
Suppose \(h(G)=3\). We first prove by induction on the order of \(G\)
that for every vertex \(v\) there is a triangle avoiding \(v\).
This stronger assertion will allow us to avoid a contracted vertex.
It holds for \(K_4\). Otherwise Lemma~\ref{lem:smith} gives a perfect
\(1\)-factorization. By Proposition~\ref{prop:fourth} there must be
a nontrivial three-edge cut. In~\eqref{eq:glue} the three positive
summands add up to three, so every \(a_i\) and \(b_i\) is one.
Both smaller graphs thus have exactly three Hamiltonian cycles.
Contract the shore containing \(v\) and apply induction with the
contracted vertex marked. The resulting triangle is wholly contained
in the other shore and survives unchanged in \(G\). Applying this
argument to both shores gives two vertex-disjoint triangles whenever
\(G\ne K_4\). For the class in \textup{(ii)} this property was also
observed by Goldwasser and Zhang~\cite[Lemma~4.1]{GZ96}.

When \(G\ne K_4\), the three edges leaving a triangle form a nontrivial
three-edge cut. By Lemma~\ref{lem:cut} we can contract the triangle
and obtain a simple cubic planar graph. The correspondence for
triangle expansion preserves the number of Hamiltonian cycles.
Repeating this contraction reduces the order by two at each step
and must end at \(K_4\). Reversing the contractions gives (ii).

In a proper three-edge colouring the three edges of a triangle have
distinct colours. Each edge leaving the triangle has the colour of
the opposite triangle edge. Thus every colouring descends under
contraction and extends uniquely under expansion. The three pairs
of opposite edges give the only colouring of \(K_4\) up to permutation.
This proves (ii) implies (iii).

Finally, under (iii) the union of any two colour classes is connected.
Otherwise interchanging the two colours on one component would give
an inequivalent colouring. We therefore have three specified cycles.
Every Hamiltonian cycle of a cubic graph has even length, so we can
alternate two colours on it and give the third colour to its complement.
By uniqueness it is one of the three specified cycles. This proves (i).
\end{proof}
\section{A parity lemma for paths in a disk}\label{sec:disk}

Let \(D\) be a graph embedded in a closed disk. Its intersection with
the boundary circle consists precisely of its vertices of degree one,
called \emph{ports}. All other vertices have degree three. An edge
may join two ports directly. A \emph{spanning path system} in \(D\)
is a collection of pairwise vertex-disjoint paths of positive length
whose ends are ports and which together cover every interior vertex.
A port is \emph{used} if it is an end of a path. A direct edge between
ports can be unused or can be a path by itself. The empty system is
permitted when there are no interior vertices. In particular no system
has a cycle component.

Fix two consecutive ports \(0,1\) and a path \(X=x_1\cdots x_n\) of
interior vertices, where \(n\ge1\). We require that
\(0x_1\cdots x_n1\) be a path bounding, together with the port-free
boundary arc from \(0\) to \(1\), a region whose interior is disjoint
from the graph. We call \(X\) the \emph{boundary path}. We use the
following notation for a path of a system with ends \(i,j\).
\[
\begin{array}{cl}
ij &\text{the path contains a vertex of }X,\\
\av{ij} &\text{the path contains no vertex of }X.
\end{array}
\]
Thus a bar indicates avoidance of \(X\). The order of \(i,j\)
in either notation is immaterial. A list of such
pairs prescribes the end pairs and their contact with \(X\). All unlisted ports
are unused. In particular, \(rt\) and \(\av{rt}\) impose different
conditions even though they have the same ends.

The systems below will be completed by adding paths outside the
disk. Two systems with the same end pairs allow the same connections
outside, even if different paths meet \(X\). We distinguish them
because the parity calculation and the identification of the specified
cycle both use this extra information.

\begin{lemma}[Disk parity]\label{lem:disk}
Suppose the ports in cyclic order are
\[
             0,\ 1,\ u,\ S,\ r,\ t,
       \qquad S=(\alpha,\gamma)\ \text{or}\ S=(\alpha,\beta,\gamma).
\]
In the first three rows of the following table, \(W\) ranges over
the consecutive pairs in the \emph{linear} list \(S\), with the path
between the two ports required to meet \(X\). The total number of
spanning path systems described by the applicable rows, summed over
these choices of \(W\), is even.
\begin{equation}\label{eq:bigtable}
\renewcommand{\arraystretch}{1.10}
\begin{array}{c@{\qquad}lll@{\qquad}l}
\toprule
\text{Row} &\multicolumn{3}{c}{\text{Paths}}&\text{Applies to}\\
\midrule
1&0r&1u&W&\text{both lists}\\
2&rt&1u&W&\text{both lists}\\
3&\av{rt}&1u&W&\text{both lists}\\
\midrule
4&\av{rt}&0\gamma&u\alpha&\text{both lists}\\
5&\av{\gamma t}&0\beta&u\alpha&|S|=3\\
6&\av{rt}&0\gamma&\alpha\beta&|S|=3\\
\bottomrule
\end{array}
\end{equation}
If instead the cyclic order is \(0,1,\alpha,\gamma,r,t\), the total
number of systems described by the following four lists is even.
\begin{equation}\label{eq:smalltable}
 (0r,\alpha\gamma),\quad(rt,\alpha\gamma),\quad
 (\av{rt},\alpha\gamma),\quad(\av{rt},0\gamma,1\alpha).
\end{equation}
\end{lemma}

For example, for eight ports and \(W=\beta\gamma\), row \(2\)
uses precisely the ports \(1,u,\beta,\gamma,r,t\). All three paths
must meet \(X\). Row \(3\) uses the same pairs, but the path between
\(r\) and \(t\) must avoid \(X\).

The lists in each count are mutually exclusive. There are four lists
for six ports, four for seven ports and nine for eight ports. The
point of the lemma is that the length of \(X\) is unrestricted.
We first explain why these particular lists arise. The proof of the
lemma occupies Sections~\ref{sec:cutpath}--\ref{sec:tables}.
\section{Finding a fourth Hamiltonian cycle}\label{sec:plane}

Throughout this section let \(G\) satisfy the hypotheses of
Proposition~\ref{prop:fourth}, and fix an embedding in the sphere.
By Lemma~\ref{lem:cut}, \(G\) is \(3\)-edge-connected. It has no
triangle, since the three edges leaving a triangle would give a
nontrivial three-edge cut. As \(G\) is Hamiltonian, it is
\(2\)-connected and every face boundary is a cycle. We use the same
letter for a face and its boundary cycle when no confusion is possible.

Two faces share at most one edge. Otherwise arcs inside the two faces
joining interior points of two shared edges would form a Jordan curve
crossing just those edges, giving a two-edge cut. Also, two faces
meeting at a vertex share an edge there, by cubicity.

Every facial cycle is chordless. Indeed, a chord together with an arc
through the face between its ends forms a Jordan curve. The internal
vertices of the two boundary arcs between its ends lie on opposite
sides. Since the only edges at either end are the chord and the two
facial edges, deleting the first and last edges of one boundary arc
disconnects the graph, a contradiction.

\subsection{The order on a face}

\begin{lemma}\label{lem:order}
The order in which a Hamiltonian cycle visits the vertices of a face
is their cyclic order on that face, up to reversal.
\end{lemma}
\begin{proof}
Let \(a,b\) be consecutive visits to the face. If \(a,b\) are
nonadjacent on its boundary, the segment of the cycle between these
visits is a crosscut of the closed disk complementary to the open face.
The two open boundary arcs between \(a\) and \(b\) both contain
vertices and are separated by the crosscut. The complementary open
arc of the Hamiltonian cycle is connected and disjoint from the
crosscut. It cannot visit vertices on both sides. Hence every two
consecutive visits are to adjacent vertices of the facial cycle.
As each vertex is visited once, this determines the cyclic order
up to reversal.
\end{proof}

Each face \(Q\) uses all three colours. Otherwise some \(C_c\)
contains all of \(Q\), although the chordless cycle \(Q\) has a
neighbour outside it at every vertex. By Lemma~\ref{lem:order},
\(C_c\) is obtained from \(Q\) by replacing every edge \(AB\) of
colour \(c\) by a path \(P\) from \(A\) to \(B\) internally disjoint from \(Q\).
The interiors of these \emph{replacement paths} partition the
vertices outside \(Q\).

We will need a second property of \(P\). If \(Y_0\) is the other face
incident with \(AB\), then
\begin{equation}\label{eq:wholeface}
                            V(Y_0)\subseteq V(P).
\end{equation}
Indeed, orient \(C_c\) from \(A\) to \(B\) along \(P\). Its first
edge at \(A\) on this path is the edge of \(Y_0-AB\) incident with
\(A\), since it leaves \(Q\). Thus the order on \(Y_0\) given by
Lemma~\ref{lem:order} runs all the way around \(Y_0-AB\) before
reaching \(B\).

\subsection{Choosing the face and the extra vertex}

By cubicity, Euler's formula gives \(\sum_Y(6-|Y|)=12\), where the sum is over
the faces and \(|Y|\) denotes the face length. Choose a face \(Y\) of
length four or five. As all three colours occur on \(Y\), some colour
\(b\) occurs only once. Write \(DE\) for the edge of colour \(b\)
on \(Y\), and \(Q\) for the other face incident with \(DE\).
Read both face boundaries starting with the directed edge
\(D\to E\). These are independent choices of direction on the two
cycles. Write the boundary of \(Y\) in the order
\[
                        D,E,Z,F,D \quad\text{or}\quad D,E,Z,J,F,D .
\]
Let \(c\) be the colour of \(EZ\), and let \(d\) be the remaining
colour. On \(Y-DE\) the colours \(c,d\) alternate. Every edge leaving
\(Y\) at \(F,J,Z\), with \(J\) omitted in the quadrilateral case,
has colour \(b\).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
\foreach \a in {0,5.35}{
 \begin{scope}[xshift=\a cm]
 \draw (-.8,0)--(3.35,0) (0,1.95)--(0,0) (2.55,0)--(2.55,1.95)
       (0,1.37)--(2.55,1.37);
 \foreach \x/\y/\pos/\t in {0/0/below/D,2.55/0/below/E,0/1.37/left/F,2.55/1.37/right/Z}
   \node[vertex,label=\pos:\(\t\)] at (\x,\y) {};
 \draw[heavy] (2.55,0)--(2.55,1.37);
 \node at (1.275,.68) {\(Y\)};
 \node at (1.275,-.39) {\(Q\)};
 \node[above] at (1.275,0) {\(b\)};
 \node[left] at (2.55,.68) {\(c\)};
 \node[above] at (3,0) {\(d\)};
 \end{scope}}
\draw[heavy] (0,0)--(0,1.37);
\node[right] at (0,.68) {\(c\)};
\node[below] at (1.275,1.37) {\(d\)};
\node[above] at (-.44,0) {\(d\)};
\begin{scope}[xshift=5.35cm]
\draw (1.275,1.37)--(1.275,1.95);
\draw[heavy] (-.8,0)--(0,0) (0,1.37)--(1.275,1.37);
\node[vertex,label=above right:\(J\)] at (1.275,1.37) {};
\node[right] at (0,.68) {\(d\)};
\node[below] at (.63,1.37) {\(c\)};
\node[below] at (1.93,1.37) {\(d\)};
\node[above] at (-.44,0) {\(c\)};
\end{scope}
\end{tikzpicture}
\caption{The two possible short faces. Heavy edges have colour \(c\)
and are omitted by \(C_c\). The upward extensions have colour \(b\).}
\label{fig:short}
\end{figure}

The vertex \(Z\) is outside \(Q\), so it lies in the interior of a
unique replacement path \(P\) for \(C_c\) on \(Q\). Let \(AB\) be
the edge it replaces, named in the forward direction on \(Q\).
The two edges of \(Q\) at \(E\) have colours \(b,d\). Thus \(AB\)
does not contain \(E\), and the cyclic order on \(Q\) is
\[
                         A,B,\ldots,D,E,\ldots,A,
\]
where \(B=D\) is allowed. This equality can occur only for a pentagon,
since the edge of \(Q\) entering \(D\) has colour \(d\) in the
quadrilateral case. The vertex \(A\) is our extra vertex.

Orient \(C_c\) along \(D\to E\). This fixes the orders on \emph{both}
\(Q\) and \(Y\) by Lemma~\ref{lem:order}. In particular \(C_c\)
traverses \(P\) from \(A\) to \(B\), and the next vertex of \(Y\)
encountered after \(E\) is \(Z\). Starting at \(E\), the cycle must
reach \(A\) before \(Z\), because \(E\) is outside \(P\) and \(Z\)
is internal to \(P\). Hence the segment of \(P\) from \(A\) to \(Z\)
meets no other vertex of \(Y\). The next edge at
\(Z\) is \(ZF\) or \(ZJ\), as appropriate. It has colour \(d\) and
the order on \(Y\) fixes its direction.
\subsection{The disk when \texorpdfstring{\(B\ne D\)}{B is distinct from D}}

Let \(Y_0\) be the other face at \(AB\). We claim that \(Y_0\)
and \(Y\) have no common vertex. Otherwise they share an edge, so
\(Q,Y_0,Y\) form a triangle in the plane dual. A drawing of this
triangle gives a Jordan curve crossing precisely three primal edges,
including \(AB\) and \(DE\). These edges form a cut, which by hypothesis
isolates a single vertex. In particular \(AB\) and \(DE\) have a common
end. This is impossible when \(B\ne D\).

Join \(A\) to \(D\) by a simple arc whose interior is in the open face
\(Q\). Take a sufficiently small closed regular neighbourhood of the
union of this arc and the closed face \(Y\). It is a disk. Delete its
interior and regard every intersection of its boundary with an edge
as a port of the remaining disk. Only \(A\) and the vertices of \(Y\) are removed. Take the
neighbourhood so narrow that every edge outside the closed face
\(Y\) meets it only in short initial segments at its removed ends. Figure~\ref{fig:cut} shows the cut
for the pentagon.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
\draw (-.84,0)--(2.95,0) (3.82,0)--(8.54,0);
\draw[densely dotted] (2.95,0)--(3.82,0);
\draw (0,0)--(0,1.55)--(1.87,1.55)--(1.87,0)
      (0,1.55)--(-.46,2.05) (1.87,1.55)--(2.33,2.05)
      (5.02,0)--(5.02,2.13) (7.82,0)--(7.82,2.13)
      (5.02,1.55)--(7.82,1.55) (6.42,1.55)--(6.42,2.13);
\draw[heavy] (0,1.55)--(1.87,1.55)--(1.87,0);
\draw[dashed,accent] (0,0) .. controls (1.32,-1.14) and (3.70,-1.14) .. (5.02,0);
\foreach \x/\y/\pos/\t in {0/0/below left/A,1.87/0/below/B,0/1.55/left/x,1.87/1.55/right/y,5.02/0/below right/D,7.82/0/below/E,5.02/1.55/left/F,6.42/1.55/below/J,7.82/1.55/right/Z}
 \node[vertex,label=\pos:\(\t\)] at (\x,\y) {};
\node at (.90,.78) {\(Y_0\)};
\node at (6.42,.65) {\(Y\)};
\node at (3.44,-.37) {\(Q\)};
\node[port,above] at (.94,1.55) {\(X\)};
\node[port,left] at (0,.77) {\(0\)};
\foreach \x/\t in {-.48/t,.92/1,4.38/u,8.25/r}
  \node[port,above] at (\x,0) {\(\t\)};
\foreach \x/\t in {5.02/\alpha,6.42/\beta,7.82/\gamma}
  \node[port,above] at (\x,2.13) {\(\t\)};
\end{tikzpicture}
\caption{The dashed arc lies in \(Q\) and is not an edge. The labels
\(0,1,u,\alpha,\beta,\gamma,r,t\) indicate where the incident edges
are cut. The heavy path is \(X\). No bound on the number of vertices
between \(x\) and \(y\) is needed.}
\label{fig:cut}
\end{figure}

Tracing the boundary of the neighbourhood gives the cyclic order
\[
                   0,\ 1,\ u,\ \alpha,\ (\beta),\ \gamma,\ r,\ t ,
\]
where parentheses indicate the port present only for a pentagon.
At \(A\), the edge leaving \(Q\) gives port \(0\), the edge \(AB\)
gives port \(1\), and the edge entering \(A\) on \(Q\) gives \(t\).
The edge entering \(D\) on \(Q\) gives \(u\) and the edge leaving
\(E\) on \(Q\) gives \(r\). The edges leaving \(Y\) at \(F,J,Z\)
give \(\alpha,\beta,\gamma\), respectively, with \(J,\beta\)
omitted for a quadrilateral. Ports are distinct cut points even
when two of the cut edges have a common end in the remaining graph.

If \(EA\) is an edge, it is cut twice and the segment between the
cuts is a direct edge from \(r\) to \(t\). Thus \(r,t\) are either
both unused or joined by this very edge, which avoids \(X\).
This excludes row \(1\) of~\eqref{eq:bigtable}, which uses \(r\)
alone, row \(2\), which requires contact with \(X\), and row \(5\),
which uses \(t\) alone. There are no further edges from \(A\) to \(Y\), since
\(Q\) is chordless and the neighbour of \(A\) off \(Q\) belongs to
\(Y_0\).

Write \(Y_0-AB\) as \(A,x,\ldots,y,B\). The path \(X\) from \(x\)
to \(B\) along this list survives intact. Together with the segments
to ports \(0,1\) it bounds an empty region of \(Y_0\) along the
new boundary. It is thus a boundary path as required in
Lemma~\ref{lem:disk}, and~\eqref{eq:wholeface} gives
\begin{equation}\label{eq:xinp}
                         V(X)\subseteq V(P).
\end{equation}

\subsection{Completing the paths}

For each system in~\eqref{eq:bigtable} we give a Hamiltonian cycle
of \(G\). Write \(U\walk V\) for the traversal from a removed vertex
\(U\) to a removed vertex \(V\) via a path of the system, including
the two segments that attach the path to \(U,V\). A single arrow
denotes an edge inside the removed part. If the path is the direct
edge from \(r\) to \(t\), the corresponding traversal simply uses \(EA\).

In rows \(1\)--\(3\), use \(1u\) to go from \(A\) to \(D\).
Follow \(Y-DE\) to \(E\), replacing the single edge whose ends
correspond to \(W\) by the path for \(W\). Return from \(E\) to \(A\)
by \(0r\) or by the path joining \(r,t\). For example, when
\(W=\beta\gamma\), the traversal is
\[
             A\walk D\to F\to J\walk Z\to E\walk A .
\]
For the other rows the traversals are as follows, omitting \(J\)
in row \(4\) for a quadrilateral.
\begin{equation}\label{eq:walks}
\renewcommand{\arraystretch}{1.15}
\begin{array}{cl}
\text{Row}&\text{Traversal}\\
\midrule
4 & A\walk Z\to (J)\to F\walk D\to E\walk A\\
5 & A\walk J\to F\walk D\to E\to Z\walk A\\
6 & A\walk Z\to J\walk F\to D\to E\walk A
\end{array}
\end{equation}
Each traversal visits all removed vertices once and uses every path
of the system once. These paths are disjoint and cover all retained
vertices, so the traversal is a Hamiltonian cycle. Moreover, the
completion map is injective. Restricting a completed cycle to the
closed remaining disk recovers the system, including the segment
of \(EA\) if it was used. Whether a path meets \(X\) is determined
by this restriction.

We claim that exactly one specified cycle belongs to the image.
Every row uses a port of \(S\), hence an edge of colour \(b\).
This excludes \(C_b\). The edge at \(r\) has colour \(d\).
Only row \(5\) omits \(r\), and this row uses both \(0\) and \(t\).
Those two edges at \(A\) have colours \(b,d\), since \(AB\) has
colour \(c\). This excludes \(C_d\).

To identify \(C_c\), follow \(P\) from \(A\) towards \(B\).
It leaves \(A\) by port \(0\). Its first visit to \(Y\) is at \(Z\),
which it enters by \(\gamma\), since \(EZ\) is omitted and \(ZF\)
or \(ZJ\) is the outgoing edge.

\casehead{The quadrilateral}
After \(Z\to F\) the cycle leaves \(F\) by \(\alpha\), as \(FD\)
has colour \(c\). It visits \(B\) before entering \(D\) by \(u\).
Indeed, the remaining segment to \(B\) and then to \(D\) cannot
revisit \(F,Z\), and the face order on \(Q\) excludes \(E,A\).
After \(D\to E\) it returns to \(A\) via \(r,t\). This is the
traversal of row \(4\).

\casehead{The pentagon}
After \(Z\to J\) the cycle leaves \(J\) by \(\beta\), as \(JF\)
has colour \(c\). The edge \(FD\) has colour \(d\), so \(F\) is
the immediate predecessor of \(D\) on \(C_c\). The segment from \(A\)
to \(Z\) belongs to \(P\), whose last vertex is \(B\). The next
edge is \(ZJ\), and \(B\) is outside \(Y\). Since \(B\) precedes
\(D\) in the order on \(Q\), the order on \(C_c\) is
\[
                 A,\ldots,Z,J,\ldots,B,\ldots,F,D,E,\ldots,A .
\]
Consequently the path from \(\beta\) to \(\alpha\) through
\(B\) lies entirely in the disk. The cycle then uses
\(F\to D\to E\) and returns to \(A\) via \(r,t\). This is row \(6\).

In both cases the path \(0\gamma\) contains \(x\) and the second
path just described contains \(B\). They both meet \(X\). The path
from \(r\) to \(t\) avoids \(X\) by~\eqref{eq:xinp}, as it is disjoint
from \(P\) inside the disk. Thus the restrictions are exactly
\[
\begin{array}{ll}
   (0\gamma,u\alpha,\av{rt}) &\text{for the quadrilateral},\\
   (0\gamma,\alpha\beta,\av{rt}) &\text{for the pentagon}.
\end{array}
\]
By the disk lemma the image of the completion map has even size.
It contains \(C_c\) but neither \(C_b\) nor \(C_d\), and hence contains
a fourth Hamiltonian cycle.
\subsection{The adjacent case \texorpdfstring{\(B=D\)}{B equals D}}

In this case \(Y\) is a pentagon and \(AB=AD\). The faces \(Y_0,Y\)
share the edge \(DF\) and have no further common vertices. The edge
\(EA\) cannot occur, as it would form a triangle with \(AD,DE\).
Take a small closed regular neighbourhood of the closed face \(Y\)
together with the edge \(AD\) itself, and remove its interior.
The six ports now occur in cyclic order
\[
                           0,\ 1,\ \alpha,\ \gamma,\ r,\ t .
\]
Ports \(0,r,t\) have the previous meanings. The edges leaving \(Y\)
at \(F,J,Z\) now give \(1,\alpha,\gamma\), respectively.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
\draw (-1,0)--(6.9,0) (0,0)--(0,1.58)--(6,1.58)--(6,0)
  (3,0)--(3,1.58) (0,1.58)--(-.45,2.03) (1.67,1.58)--(2.07,2.03)
  (4.5,1.58)--(4.5,2.16) (6,1.58)--(6,2.16);
\draw[heavy] (0,1.58)--(1.67,1.58);
\foreach \x/\y/\pos/\t in {0/0/below/A,3/0/below/{B=D},6/0/below/E,0/1.58/above right/x,1.67/1.58/below/y,3/1.58/above/F,4.5/1.58/below/J,6/1.58/right/Z}
  \node[vertex,label=\pos:\(\t\)] at (\x,\y) {};
\node at (1.5,.72) {\(Y_0\)};
\node at (4.5,.72) {\(Y\)};
\node[port,above] at (.85,1.58) {\(X\)};
\node[port,left] at (0,.77) {\(0\)};
\foreach \x/\t in {-.53/t,6.52/r}
  \node[port,above] at (\x,0) {\(\t\)};
\node[port,below] at (2.36,1.58) {\(1\)};
\foreach \x/\t in {4.5/\alpha,6/\gamma}
  \node[port,above] at (\x,2.16) {\(\t\)};
\end{tikzpicture}
\caption{When \(B=D\), port \(1\) is on the edge from \(F\) to
\(y\). The path \(X\) is the part of \(Y_0\) remaining after the
deletion of \(A,D,F\).}\label{fig:six}
\end{figure}

Write \(Y_0-AD\) as \(A,x,\ldots,y,F,D\). As shown in
Figure~\ref{fig:six}, the remaining \(x,y\)-path \(X\) is a boundary
path between the neighbours of \(0,1\), and~\eqref{eq:wholeface}
still gives \(V(X)\subseteq V(P)\). At this stage \(x=y\) is allowed.

For the first three lists of~\eqref{eq:smalltable} use the first
traversal below, and for the last list use the second.
\[
\begin{aligned}
    &A\to D\to F\to J\walk Z\to E\walk A,\\
    &A\walk Z\to J\walk F\to D\to E\walk A .
\end{aligned}
\]
In the first traversal the path between \(J\) and \(Z\) is
\(\alpha\gamma\), and the return from \(E\) uses \(0r\), \(rt\)
or \(\av{rt}\). In the second traversal the paths in order are
\(0\gamma,1\alpha,\av{rt}\). These completions are again injective
by restriction. All four lists
use \(\gamma\) and \(r\), excluding \(C_b,C_d\). In \(C_c\) the path
\(P\) starts at \(A\) via \(x\), reaches \(Z\) by \(\gamma\), and
uses \(ZJ\). Since \(JF\) has colour \(c\), the cycle leaves \(J\)
by \(\alpha\) and enters \(F\) from \(y\) before taking \(FD\).
In particular the order along \(P\) is
\[
                    A,x,\ldots,Z,J,\ldots,y,F,D .
\]
The two occurrences indicated by \(x\) and \(y\) are separated by
\(Z,J\), so \(x=y\) would contradict simplicity of \(P\).
The paths from \(0\) to \(\gamma\) and from \(\alpha\) to \(1\)
therefore meet \(X\) at \(x\) and \(y\), respectively. After
\(D\to E\) the return to \(A\) via \(r,t\) is internally disjoint
from \(P\), so it avoids \(X\).
We have obtained the last list of~\eqref{eq:smalltable}, with the stated completion.
Evenness now gives a fourth Hamiltonian cycle. This proves
Proposition~\ref{prop:fourth} subject only to Lemma~\ref{lem:disk}.
\section{Cutting off the boundary path}\label{sec:cutpath}

We return to the disk \(D\) in Section~\ref{sec:disk}. In the next
two sections there can be any number of ports besides \(0,1\).
Call these the \emph{old ports}, ordered along the boundary from \(1\)
to \(0\) on the arc containing them. A path \emph{meets} \(X\) if it
contains a vertex of \(X\), and \emph{avoids} \(X\) otherwise.

Two observations about the embedding will be used repeatedly.
First, the paths of a system give a noncrossing pairing of its used
ports. Second, if a path avoiding \(X\) joins two old ports, every
used port strictly between them in the old order must be paired
within that interval by a path avoiding \(X\). Indeed, the path
separates this boundary interval from \(0,1\) and all of \(X\).

\subsection{The order of the paths meeting \texorpdfstring{\(X\)}{X}}

\begin{lemma}\label{lem:orderpaths}
Given a spanning path system, list in reverse order the old ports
belonging to paths that meet \(X\). Prepend \(0\) if used, and append
\(1\) if the resulting length is odd. Pair successive entries, starting
with the first two. These are precisely the ends of the paths meeting
\(X\), in the order in which the paths are first encountered along
\(X\) from \(x_1\) to \(x_n\).
\end{lemma}

\begin{proof}
Remove the empty region at \(0X1\) together with a thin neighbourhood
of the path \(0x_1\cdots x_n1\), leaving a smaller closed disk.
At each \(x_j\) cut the edge not on this path to obtain a new port
\(j'\). The new ports occur consecutively on the boundary in the
order \(1',\ldots,n'\), followed by the old ports in their original
order. An edge between vertices of \(X\) other than a path edge
leaves a direct edge between two new ports. An edge from \(X\) to
an old port likewise leaves a direct edge. Restricting a spanning
path system to the smaller disk gives a spanning path system there.

Write \(e_0=0x_1\), \(e_n=x_n1\), and \(e_j=x_jx_{j+1}\) for
\(1\le j<n\). To restore the system, let \(\epsilon_j\) be the
indicator of use of \(e_j\), and let \(d_j\) indicate use of \(j'\).
The degree requirement at \(x_j\) is
\begin{equation}\label{eq:degree}
          \epsilon_{j-1}+\epsilon_j+d_j=2\qquad(1\le j\le n),
\end{equation}
an equality of integers. Once the use of \(0\) is fixed, there is at
most one restoration. A used new port reverses the edge status,
whereas an unused new port requires both adjacent edges to be used.

Suppose that a path in the smaller disk joins two new ports \(i',j'\)
with \(i<j\). All used new ports strictly between them pair internally
by noncrossing. The number of used new ports from \(i'\) through \(j'\)
is therefore even, so \(\epsilon_{i-1}=\epsilon_j\).

If both are zero, the vertices \(x_i,\ldots,x_j\), together with
the paths paired within this interval and the selected edges there,
form a nonempty \(2\)-regular subgraph. This is impossible. Thus
both are one. It follows that \(\epsilon_i=\epsilon_{j-1}=0\).
If \(j>i+1\), consider just \(x_{i+1},\ldots,x_{j-1}\).
All used new ports in this strict interior are paired there.
As the two bounding edges are unused, the degree equations again
force a nonempty \(2\)-regular subgraph. Hence \(j=i+1\). The path between these two new ports
simply replaces the edge \(e_i\) in the restored system.

After these detours are regarded as single steps along \(X\), every
remaining used new port leads to an old port. Noncrossing forces these
old ports to occur in reverse order. If \(e_0\) is used, the first
path starts at \(0\). Otherwise the first old port encountered starts
the first path. By~\eqref{eq:degree}, each encounter closes an open
path or starts a new one if there is no open path. A final unpaired entry is joined
to \(1\). This is precisely the stated procedure.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
\foreach \a in {0,5.2}{
  \begin{scope}[xshift=\a cm]
  \draw (-.77,0)--(3.1,0);
  \draw[heavy] (0,0) .. controls (.3,1.45) and (2.03,1.45) .. (2.33,0);
  \end{scope}}
\draw[heavy] (0,0)--(2.33,0) (4.43,0)--(5.2,0) (7.53,0)--(8.3,0);
\foreach \x in {0,2.33,5.2,7.53} \node[vertex] at (\x,0) {};
\node[below] at (1.165,-.08) {A closed component};
\node[below] at (6.365,-.08) {A detour};
\end{tikzpicture}
\caption{A path joining new ports, shown after reattachment.
Heavy edges are used. For a pair with no used new port in between,
the left choice closes a cycle. The right choice is possible only
when the two vertices are consecutive on \(X\).}\label{fig:detour}
\end{figure}

\subsection{Two counts with signs}\label{sub:signs}

From now through Section~\ref{sec:tables} we count in \(\Ftwo\).
For clarity in concatenating words, we use the letters
\(\p,\m,\z\) for a positive sign, a negative sign and a blank,
respectively. A word \(w\) on the old ports specifies which of them
are used, precisely those with a sign. Every path avoiding \(X\)
must have opposite signs at its ends.

For paths meeting \(X\) we need a rule which can allow two positive
ends and which distinguishes the first path from later ones.
We define two counts \(F_1(w),F_2(w)\) in the \emph{original} disk.
For \(F_1\) require port \(0\) to be used, and for \(F_2\) require it
to be unused. The use of \(1\) is then determined by the even number
of used ports. Whenever used, \(0\) and \(1\) are positive.

Read the pairs of signs of the paths meeting \(X\) in the order of
Lemma~\ref{lem:orderpaths}. For \(F_2\) only, place one extra pair
\(\p\p\) at the beginning. This pair has no corresponding path.
Apply the following rule to the list.
\begin{itemize}
\item A pair \(\p\p\) is always allowed. A pair \(\m\m\) is never allowed.
\item A mixed pair \(\p\m\) or \(\m\p\) is allowed exactly when
the number of preceding \(\p\p\) pairs is odd.
\end{itemize}
The value of \(F_i(w)\) is the parity of the number of systems meeting
all the requirements. Pairs from paths avoiding \(X\) do not enter
the list.

The reason for counting preceding \(\p\p\) pairs is local. In the
proof of Lemma~\ref{lem:insert} we will insert a mixed pair either
immediately before or immediately after a \(\p\p\) pair. The rule
ensures that exactly one of the two positions is allowed, whatever
the earlier pairs may be.

\casehead{Example}
Give the old ports \(u,\alpha,\gamma,r,t\) the word
\(w=\p\p\p\p\m\). In \(F_1(w)\), if the path at \(t\) meets \(X\),
its other end is \(0\). This would be a mixed first pair, which is
forbidden. Hence \(t\) is paired by a path avoiding \(X\), necessarily
to \(r\). Indeed, if it skipped a used port, all the skipped ports
would have to pair internally with opposite signs, yet they are all
positive. The remaining paths meet \(X\) and give the pairs
\(0\gamma,\alpha u\). Thus \(F_1(w)\) counts exactly row \(4\)
of~\eqref{eq:bigtable}. In \(F_2(w)\) the extra positive pair allows
a mixed pair on the first actual path meeting \(X\).
Figure~\ref{fig:example} illustrates the two counts.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[diagram,x=1cm,y=1cm]
\foreach \a in {0,5.95}{
 \begin{scope}[xshift=\a cm]
 \draw[thin,black!55] (0,0) rectangle (5,2.08);
 \draw (.9,2.08)--(.9,1.34)--(4.32,1.34)--(4.32,2.08);
 \draw[heavy] (.9,1.34)--(2.08,0) (3.05,1.34)--(3.05,0)
   (4.32,1.34)--(4.32,0) (.32,0) .. controls (.54,.61) and (1.03,.61) .. (1.25,0);
 \foreach \x/\t in {.32/t^{-},1.25/r^{+},2.08/\gamma^{+},3.05/\alpha^{+},4.32/u^{+}}
    \node[vertex,label=below:\(\t\)] at (\x,0) {};
 \node[above] at (2.48,1.34) {\(X\)};
 \end{scope}}
\draw[heavy] (.9,2.08)--(.9,1.34) (3.05,1.34)--(4.32,1.34)
  (6.85,1.34)--(9,1.34) (10.27,1.34)--(10.27,2.08);
\foreach \x in {.9,3.05,4.32,6.85,9,10.27} \node[vertex] at (\x,1.34) {};
\foreach \x/\t in {.9/0^{+},4.32/1,6.85/0,10.27/1^{+}}
  \node[vertex,label=above:\(\t\)] at (\x,2.08) {};
\end{tikzpicture}
\caption{Two systems in the same disk. The horizontal three-vertex
path is \(X\). The heavy edges give row \(4\) on the left and row \(3\)
on the right. An unused port carries no sign.}\label{fig:example}
\end{figure}
\section{A parity identity for the two counts}\label{sec:transfer}

For a word \(w\) over \(\{\p,\m,\z\}\), let \(\dword w\) be the formal
sum over \(\Ftwo\) of the words obtained by making one of the changes
\[
                       \m\longmapsto\z,\qquad
                       \z\longmapsto\p
\]
at one position. A positive sign allows no change. Extend \(\dword\)
and all functions of words linearly, using concatenation distributively.
In particular,
\[
   \dword(ab)=(\dword a)b+a(\dword b),\qquad
   \dword(\m\z\p)=\z\z\p+\m\p\p .
\]
A word consisting entirely of positive signs admits
no change, so its image under \(\dword\) is zero.

\begin{lemma}\label{lem:transfer}
For every old-port word \(w\) and every boundary path \(X\),
\begin{equation}\label{eq:transfer}
             F_1(\dword w)+F_1(w)+F_2(w)=0 .
\end{equation}
\end{lemma}

The proof has two ingredients. For ordinary paths whose ends have
opposite signs, summing over one change gives zero. For paths along
the boundary, a change can be expressed by inserting a positive sign
in either of two positions. We prove the two identities separately
and then combine them by cutting off \(X\).

\subsection{The identity without a boundary path}

For a disk graph with all ports labelled by a word \(v\), let \(N(v)\)
count spanning path systems modulo two, using exactly the signed ports
and requiring opposite signs at the ends of every path. No boundary
path is designated in \(N\).

\begin{lemma}\label{lem:ordinary}
For every such graph and word \(v\),
\begin{equation}\label{eq:N}
                             N(\dword v)=0 .
\end{equation}
\end{lemma}

\begin{proof}
At each interior vertex put \(\p,\m,\z\), once each, on its three
incident half-edges. Here \(\p\) indicates an edge directed into the
vertex, \(\m\) an edge directed out, and \(\z\) an unused edge.
On an edge to a port put the port letter on the half-edge at the
interior vertex. A positive port is therefore the start of a
directed path and a negative port is its end. On an internal edge allow the three pairs
\(\p\m,\m\p,\z\z\). These are also the allowed inputs on a direct
edge between ports.

For fixed \(v\), the parity of the number of such labellings is \(N(v)\).
The used edges give directed paths and directed cycles. The direction
on each path is forced by its two port signs. If the underlying
subgraph has \(k>0\) cycle components, it has \(2^k\) choices of
directions on them and contributes zero.

First leave all the interior vertices separate, with one free end for
each incident half-edge. At one vertex, if a single change can make
the three letters distinct, two input letters must be equal and
either occurrence admits that change. Thus there are zero or two
successful changes. On a direct edge between ports, the only inputs
admitting a successful change are \(\m\z,\z\m\), each with two choices.
The identity holds for a disjoint union of these pieces by grouping
changes according to the piece in which they occur.

To join two free ends, sum over the three allowed inputs at these
ends, represented by the formal sum
\[
                         K=\p\m+\m\p+\z\z .
\]
We have \(\dword K=\p\z+\z\p+\p\z+\z\p=0\).
Write \(L\) for the parity of the labelling count before joining the
ends, with those positions listed last. The new count is
\(L'(v)=L(vK)\), so
\[
  0=L\bigl(\dword(vK)\bigr)
    =L\bigl((\dword v)K\bigr)+L(v\,\dword K)=L'(\dword v).
\]
Joining the ends successively proves the assertion.
\end{proof}

\subsection{An insertion identity}\label{sub:insert}

We encode the rule for the ordered pairs by a function \(R\) of a
word \(s\). Its value is one if both of the following tests succeed,
and zero otherwise.
\begin{enumerate}
\item Each blank \(\z\) is preceded by an odd number of nonblank
letters.
\item Delete all blanks. If the number of remaining letters is odd,
append \(\p\). Group the letters in consecutive pairs starting from
the left and apply the rule in Section~\ref{sub:signs}.
\end{enumerate}
For example, the empty word has value one. For every word \(s\),
\begin{equation}\label{eq:end}
                              R(s\p)=R(s).
\end{equation}
When the number of nonblank letters in \(s\) is odd, the new \(\p\)
is the sign that would have been appended. Otherwise the only new
pair is a final \(\p\p\).

\begin{lemma}\label{lem:insert}
For any words \(a,b\) and a single letter \(x\),
\begin{equation}\label{eq:insert}
          R\bigl(a(\dword x)b\bigr)=R(a\p xb)+R(ax\p b).
\end{equation}
\end{lemma}

\begin{proof}
For \(x=\p\) the left side is zero and the right side consists of
two identical terms. For \(x=\z\), exactly one position of the
inserted \(\p\) makes the indicated blank legal. Removing that blank
leaves \(a\p b\), and all other blanks have the same test as in this
word.

For \(x=\m\) the assertion reads
\begin{equation}\label{eq:collapse}
                R(a\z b)=R(a\p\m b)+R(a\m\p b).
\end{equation}
The tests at blanks in \(a,b\) agree in all three words, since the
middle blocks have zero or two nonblank letters. If \(a\) has an even
number of nonblank letters, the indicated blank on the left fails
its test. On the right the two inserted letters form a mixed pair
in either order, so the values agree.

Suppose now that \(a\) has an odd number of nonblank letters.
Let \(u\) be its last nonblank letter, and \(v\) the first nonblank
letter of \(b\), using the appended \(\p\) if necessary. The single
pair \(uv\) on the left is replaced on the right by one of
\[
                       u\p\mid\m v,\qquad u\m\mid\p v .
\]
If \(uv=\p\p\), the two replacements put a mixed pair immediately
before or after a \(\p\p\) pair. Exactly one of the two positions
is allowed. If \(uv\) is mixed, one replacement contains \(\m\m\)
and the other consists of two consecutive mixed pairs. These two
are allowed together precisely when the original mixed pair was
allowed. If \(uv=\m\m\), both replacements contain \(\m\m\).
Every allowed replacement preserves the number of \(\p\p\) pairs,
so all subsequent tests agree. This proves~\eqref{eq:collapse}.
\end{proof}

Apply~\eqref{eq:insert} at every position of \(s\), with a fixed
initial \(\p\) preceding \(s\). Each insertion between two consecutive
letters of \(s\) occurs twice. Only the two end insertions remain,
and by~\eqref{eq:end} we have
\begin{equation}\label{eq:tel}
    R\bigl(\p\,\dword s\bigr)
        =R(\p\p s)+R(\p s\p)=R(\p\p s)+R(\p s).
\end{equation}
\subsection{Summing over the new ports}

\begin{proof}[Proof of Lemma~\ref{lem:transfer}]
Cut off \(X\) as in Lemma~\ref{lem:orderpaths} and write \(N'\) for
the ordinary count in the smaller disk, with the \(n\) new ports
listed first, followed by the old ports. Denote by \(\iota\) the
operation interchanging \(\p\) and \(\m\) and fixing \(\z\) at every
position, without changing the order. We claim that for \(i=1,2\),
\begin{equation}\label{eq:restore}
 F_i(w)=\sum_{s\in\{\p,\m,\z\}^n} R(\p^i s)\,N'(\iota(s),w),
\end{equation}
where \(\p^i\) denotes \(i\) copies of \(\p\).
Expand the count \(N'\) on the right before reducing modulo two,
and group its summands by the underlying \emph{unoriented} system
in the smaller disk. On the left we group systems by their
restriction to the same disk.

Fix such a system using exactly the prescribed old ports.
Paths with both ends old are exactly the paths avoiding \(X\)
upon restoration. If any such path has equal end signs, both contributions
vanish. Otherwise these paths impose no further condition.
A path from a new to an old port forces the letter of \(s\) at that
new port to be the sign of the old port, because the input to \(N'\)
is \(\iota(s)\). An unused new port forces a blank.

\casehead{No path joins two new ports}
In this case \(s\) is determined. The prefix has odd length for
\(F_1\), when \(e_0\) is used, and even length for \(F_2\), when
\(e_0\) is unused. Just before the \(j\)-th letter of \(s\), the number of
nonblank letters read, including the prefix, is odd precisely when
\(e_{j-1}\) is used, provided restoration has succeeded so far.
Indeed, each nonblank letter reverses the parity, and a blank can
be read only if that parity is odd. This is exactly the update
in~\eqref{eq:degree}. No cycle can be created. Indeed, \(X\) itself is a path,
and every used edge leaving it leads to an old port.

After deleting blanks, the letters from \(s\) give the signs of the
old ports on paths meeting \(X\), in reverse order. The prefix is
the sign at \(0\) for \(F_1\) or the extra pair for \(F_2\).
A final \(\p\) is appended exactly when \(1\) is used. By
Lemma~\ref{lem:orderpaths} these are precisely the pairs tested in
\(F_i\). In Figure~\ref{fig:example}, for instance, the three new ports
lead to \(\gamma,\alpha,u\) in that order, so \(s=\p\p\p\) in both
panels. The left panel has prefix \(\p\), whereas the right panel
has prefix \(\p\p\) and needs the final sign at \(1\).

\casehead{Some path joins two new ports}
The pairs of new ports form disjoint or nested intervals.
Process them from the inside out. At each step choose a pair
containing no unprocessed pair in its interior. No port strictly
inside it can lead to an old port, by noncrossing. Thus its
interior consists only of unused positions and of intervals
already replaced by blanks. Holding the letters outside the pair
fixed, sum over the two orders of the opposite signs at its ends.

If there is at least one intervening blank, the sum is zero. Indeed,
if the number of nonblank letters before the pair is odd, the first
intervening blank fails its test. If it is even, deleting the blanks
makes the two signs a single mixed pair, and reversing it has no effect.
This agrees with Lemma~\ref{lem:orderpaths}, since a detour between
nonconsecutive vertices cannot be restored.

For consecutive positions the two contributions are
\(R(a\p\m b)\) and \(R(a\m\p b)\), where \(a\) includes the prefix.
By~\eqref{eq:collapse} their sum is \(R(a\z b)\). The one blank
demands that the incoming boundary edge be used and leaves the
outgoing edge used. These are precisely the conditions for the
detour in Figure~\ref{fig:detour}. Replacing the two positions by
one blank records this requirement and preserves the fact that the
restored path meets \(X\).

It is important that each replacement leaves a blank. A nonempty
interval between two ends can never disappear. Thus any pair that
was nonconsecutive in the original order gives zero when processed,
unless cancellation has already occurred. By
Lemma~\ref{lem:orderpaths} the same system has no restoration.

It remains to consider disjoint pairs that were all consecutive
originally. The shortened word now has one blank for each detour.
At a blank representing \(i',(i+1)'\), the unique possible
restoration uses
\[
                 (\epsilon_{i-1},\epsilon_i,\epsilon_{i+1})=(1,0,1).
\]
Conversely these three values satisfy both degree equations and
replace just the step \(x_ix_{i+1}\) by the given path through the
smaller disk. The detours have disjoint interiors, so inserting them
creates no closed component and changes neither the ends nor the
order of the paths meeting \(X\). Hence the earlier argument with
no pairs of new ports applies to the shortened word. This proves
equality of contributions for each fixed restriction, and establishes
\eqref{eq:restore}.

\casehead{Moving a change from old ports to new ports}
Lemma~\ref{lem:ordinary} in the smaller disk gives
\[
               N'(\iota(s),\dword w)=N'(\dword\iota(s),w).
\]
If a single change takes \(\iota(s)\) to \(\iota(t)\), a single
change at the same position takes \(t\) to \(s\). Indeed, \(\iota\)
reverses the arrows in \(\m\to\z\to\p\). We can therefore reindex
the sum over single changes and use~\eqref{eq:tel} to obtain
\begin{align*}
 F_1(\dword w)
    &=\sum_s R(\p s)N'(\dword\iota(s),w)\\
    &=\sum_t R(\p\,\dword t)N'(\iota(t),w)\\
    &=\sum_t \bigl(R(\p\p t)+R(\p t)\bigr)N'(\iota(t),w)\\
    &= F_2(w)+F_1(w).
\end{align*}
This is~\eqref{eq:transfer}.
\end{proof}
\section{Proof of the disk parity lemma}\label{sec:tables}

We now evaluate~\eqref{eq:transfer} on a few old-port words.
In the following computations each list of pairs stands for the
parity of the number of spanning path systems with exactly that list.
Thus two occurrences of the same list cancel.

\subsection{Seven and six ports}

For old ports \(u,\alpha,\gamma,r,t\), take
\(w=\p\p\p\p\m\). The three terms of~\eqref{eq:transfer} are
\[
              F_1(\p\p\p\p\z),\qquad F_1(w),\qquad F_2(w).
\]
The first has only positive used ports, so every path meets \(X\).
The ordered list is \(0,r,\gamma,\alpha,u,1\), giving row \(1\)
of~\eqref{eq:bigtable}. The second is row \(4\), by the example in
Section~\ref{sub:signs}.

In the third term port \(0\) is unused. If the path at \(t\) meets
\(X\), the list is \(t,r,\gamma,\alpha,u,1\). The initial extra pair
in \(F_2\) allows the mixed pair \(tr\), and all later pairs are
positive. This gives row \(2\). If the path at \(t\) avoids \(X\),
it must join \(t\) to \(r\), leaving the list \(\gamma,\alpha,u,1\).
This gives row \(3\). In each case the indicated pairs satisfy every
sign requirement, so every system of the indicated type contributes.
This proves the seven-port assertion.

For six ports omit \(u\) and take \(w=\p\p\p\m\).
The same argument now changes the use of port \(1\) in each list.
The contributions are
\[
\begin{array}{c@{\quad}l}
  F_1(\dword w) & (0r,\alpha\gamma),\\
  F_1(w) & (\av{rt},0\gamma,1\alpha),\\
  F_2(w) & (rt,\alpha\gamma),\quad(\av{rt},\alpha\gamma).
\end{array}
\]
Their sum is zero by~\eqref{eq:transfer}, proving~\eqref{eq:smalltable}.

\subsection{Eight ports}

Write the old ports as \(u,\alpha,\beta,\gamma,r,t\). Apply
\eqref{eq:transfer} to each of the two words
\[
                w'=\p\p\p\z\p\m,\qquad
                w''=\p\z\p\p\p\m
\]
and add the results. The two terms obtained by changing the blank
to a positive sign coincide and cancel. For all other terms the blank
is an unused port, so the seven-port computation applies after it is
skipped. We obtain rows \(1\)--\(3\) for \(W=\alpha\beta\) and for
\(W=\beta\gamma\), together with
\begin{equation}\label{eq:extra}
           (\av{rt},0\beta,u\alpha),\qquad
           (\av{rt},0\gamma,u\beta).
\end{equation}
It remains to show that these two lists together with rows \(4\)--\(6\)
have even total count.

These five lists have a common description. Omit one of the first
five old ports, and write the remaining four in order as \(i,j,k,\ell\).
The list is \((\av{\ell t},0k,ij)\). We display the five choices to make
the cancellation explicit.
\begin{equation}\label{eq:five}
\renewcommand{\arraystretch}{1.1}
\begin{array}{c@{\qquad}lll@{\qquad}l}
\toprule
\text{Omitted port}&\multicolumn{3}{c}{\text{Paths}}&\text{Source}\\
\midrule
 u       & \av{rt}&0\gamma&\alpha\beta&\text{row }6\\
 \alpha  & \av{rt}&0\gamma&u\beta&\eqref{eq:extra}\\
 \beta   & \av{rt}&0\gamma&u\alpha&\text{row }4\\
 \gamma  & \av{rt}&0\beta &u\alpha&\eqref{eq:extra}\\
 r       & \av{\gamma t}&0\beta&u\alpha&\text{row }5\\
\bottomrule
\end{array}
\end{equation}

Let \(V\) be the formal sum of the five words with a single negative
sign and four positive signs on the first five old ports. Give \(t\)
a negative sign. Equation~\eqref{eq:transfer} applied to \(V\m\) gives
\begin{equation}\label{eq:involution}
  0=F_1\bigl((\dword V)\m\bigr)+F_1(V\z)+F_1(V\m)+F_2(V\m).
\end{equation}
In the first term the only change within each summand of \(V\)
replaces its negative sign by a blank. The pair \(0t\) would be a
forbidden first mixed pair. Thus \(t\) must be joined by a path
avoiding \(X\) to the last used positive port \(\ell\), since it cannot
skip any used positive ports. The remaining list is \(0,k,j,i\).
This gives precisely~\eqref{eq:five}.

We show that the last three terms in~\eqref{eq:involution} each
vanish. Fix one of these terms and a system together with an assignment
of signs counted in it. Let \(q\) be the unique negative port among
the first five. We claim that the other end of its path is also among
the first five.

It cannot be \(t\), which is either unused or negative. It cannot
be \(0\), since \(0\) is used only in \(F_1\) and a mixed pair \(0q\)
would come first.

Suppose the other end were \(1\). In both \(F_1(V\z)\) and \(F_2(V\m)\)
there are already six used ports apart from \(1\), so \(1\) is unused.
This leaves only \(F_1(V\m)\). By Lemma~\ref{lem:orderpaths} a
pair ending at \(1\) is last in the list of paths meeting \(X\). In that term
the path at \(t\) avoids \(X\), as \(0t\) is forbidden. It uses one
of the four positive old ports. The remaining three positive old
ports must all belong to paths meeting \(X\), since the two negative
ports \(q,t\) have already been paired. Together with \(0\) they
form exactly two positive pairs preceding the final pair \(q1\).
The latter mixed pair is therefore forbidden.

It follows that \(q\) is paired to a positive port among the first
five. Interchange the signs at the ends of this one path. The new
assignment is still a summand of the same term. A path avoiding
\(X\) still has opposite signs, and on a path meeting \(X\) the
interchange merely reverses a mixed pair. The rule for this pair
and all subsequent pairs is unchanged. This is a fixed-point-free
involution, as required.

By~\eqref{eq:involution} the total count in~\eqref{eq:five} is even.
Adding this identity to the sum for \(w',w''\) cancels precisely
\eqref{eq:extra} and leaves~\eqref{eq:bigtable}. This completes the
proof of Lemma~\ref{lem:disk}, and hence of Proposition~\ref{prop:fourth}
and Theorem~\ref{thm:main}.\qed
\section{Consequences for the number of cycles}\label{sec:conseq}

Theorem~\ref{thm:main} excludes the value three in the following
spectrum. The constructions for the other values are already
known~\cite[Section~3.3]{GMZ}.

\begin{corollary}\label{cor:spectrum}
The possible numbers of Hamiltonian cycles of triangle-free cubic
planar graphs are \(0\) and all integers at least \(4\).
The same set of values occurs for cyclically \(4\)-edge-connected
cubic planar graphs of order at least six.
\end{corollary}

\begin{proof}
Lemma~\ref{lem:smith} excludes \(1,2\), and Theorem~\ref{thm:main}
excludes \(3\) for the triangle-free class. The second class is
contained in the first. Indeed, if a graph in the second class had
a triangle, the remaining \(m\ge3\) vertices would induce
\((3m-3)/2\ge m\) edges and hence contain a cycle. The three edges
leaving the triangle would then give a forbidden cut.

Conversely, Goedgebeur, Meersman and Zamfirescu~\cite[Section~3.3]{GMZ}
realize \(0\) and every integer at least \(4\) by cyclically
\(4\)-edge-connected cubic planar graphs. For the value \(0\) they
use the planar cubic hypohamiltonian graphs of
Thomassen~\cite{Thomassen81}. None of these examples is \(K_4\),
so all have order at least six and belong to both classes.
\end{proof}

For a graph with a perfect \(1\)-factorization we can also bound
\(h(G)\) using the decomposition in Lemma~\ref{lem:cut}. Repeatedly
split a graph at any nontrivial three-edge cut until no such cut
remains in any piece. This terminates because both children in a
split are smaller than their parent. Count the final pieces with
multiplicity.

\begin{corollary}\label{cor:quant}
Let \(G\) be a cubic planar graph with a perfect \(1\)-factorization.
In any such decomposition let \(s\) be the number of final pieces
not isomorphic to \(K_4\). Then
\[
\begin{array}{ll}
             h(G)=3       &\text{if }s=0,\\
             h(G)\ge 6    &\text{if }s=1,\\
             h(G)\ge 4s+3 &\text{if }s\ge2 .
\end{array}
\]
\end{corollary}

\begin{proof}
For a final piece isomorphic to \(K_4\) the conclusion is immediate.
For any other final piece, Proposition~\ref{prop:fourth} gives a
cycle in addition to the three specified cycles. The specified
cycles cover each edge exactly twice. By Lemma~\ref{lem:smith}
the additional cycles must still cover each edge an even number of
times. There cannot be just one additional cycle, or just two, as
two would have identical edge sets. Thus there are at least six
cycles in total.

Induct up the decomposition, using \(s_1,s_2\) for the two counts
at a split and \(h_j=h(G_j)\). Then \(s=s_1+s_2\). If \(s_1=0\),
then \(h_1=3\), so \(a_i=1\) for every \(i\) in~\eqref{eq:glue}
and \(h(G)=h_2\). The case \(s_2=0\) is symmetric.

Assume \(s_1,s_2\ge1\). If \(h_1,h_2>6\), then \(h_j\ge4s_j+3\)
by induction and integrality. As \((a_i-1)(b_i-1)\ge0\), we obtain
\[
                        h(G)\ge h_1+h_2-3\ge4s+3 .
\]
Otherwise suppose by symmetry that \(h_1=6\). Then \(s_1=1\).
Each \(a_i\) counts the cycles of \(G_1\) avoiding the remaining
cut edge, so it is even by Lemma~\ref{lem:smith}. Three positive
even integers summing to six must all be two. Thus
\[
              h(G)=2h_2\ge 2(4s_2+2)\ge4(s_2+1)+3,
\]
where the last inequality uses \(s_2\ge1\).
\end{proof}

\clearpage
\pdfbookmark[1]{Declaration of AI use}{AIuse}
\section*{Declaration of AI use}
AI tools were used to assist in developing the proofs and preparing
the manuscript. The authors are continuing to revise the manuscript
and to deepen their understanding of the arguments.

\pdfbookmark[1]{References}{biblio}

\end{document}